\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.22in,textheight=9.2in]{geometry}
\usepackage{amssymb,booktabs,graphicx}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Minimum permanents and equality cases in Ryser's design conjecture at orders 13 and 15},
  pdfauthor={ethduke},pdfsubject={Minimum permanents of regular zero-one matrices},
  pdfkeywords={Permanent, Ryser's design conjecture, symmetric designs, perfect matchings, Lean}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\per}{\operatorname{per}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\key}[1]{\texttt{#1}}
\newcommand{\bin}[2]{\binom{#1}{#2}}
\newcommand{\sub}[1]{\subsection*{#1}}
\newcommand{\sect}[1]{\subsection*{#1}}
\newcommand{\pg}{\mathrm{PG}(2,3)}

\title[Minimum permanents and Ryser's design conjecture]{Minimum permanents and equality cases in Ryser's design conjecture at orders 13 and 15}
\author{ethduke}
\thanks{ORCID \href{https://orcid.org/0009-0009-3990-3016}{0009-0009-3990-3016}. Author profile at \href{https://github.com/ethduke}{github.com/ethduke}.}
\date{}
\begin{document}
\begin{abstract}
Among binary matrices of order thirteen with four ones in every row and column, the projective plane of order three uniquely minimizes the permanent up to relabelling. We prove the stronger bound $\per A\ge 3852+37C/50$, where $C$ counts all-one rectangles of size two by two. At order fifteen with line sum seven, the minimum is $24\,567\,424$. Exactly two classes attain it. They are symmetric designs exchanged by transposition. The proof couples consecutive layers of the signed permanent expansion. Where a seven-by-seven block contains very few ones, a direct matching count replaces that expansion. We supply integer certificates, a standalone computational replay and Lean proofs of both minima and all equality cases.
\end{abstract}
\maketitle

\section{Introduction}
Let $\Lambda_v^k$ denote the set of $v\times v$ zero--one matrices with all row and column sums equal to $k$. For $A\in\Lambda_v^k$, the permanent
\[
  \per A=\sum_{\pi\in S_v}\prod_{i=1}^v A_{i,\pi(i)}
\]
counts perfect matchings in the $k$-regular bipartite graph with biadjacency matrix $A$.

A symmetric $(v,k,\lambda)$ design has incidence matrix $A\in\Lambda_v^k$ satisfying $AA^{\mathsf T}=(k-\lambda)I+\lambda J$, where $J$ is the all-ones matrix. Ryser's conjecture \cite{ryser}, in the form of \cite[Conjecture~5]{survey}, asserts that whenever such a design exists, an incidence matrix of such a design minimizes the permanent on $\Lambda_v^k$.

Wang and Zhu \cite{wz} established the $(13,9,6)$ case. Complementation maps $\Lambda_{13}^9$ onto $\Lambda_{13}^4$ but does not preserve the permanent. We resolve the $(13,4,1)$ and $(15,7,3)$ cases and classify all minimizers. We allow repeated rows and columns.
We regard two matrices as equivalent if independent permutations of rows and columns carry one to the other. Transposition is a separate operation.
\begin{theorem}
For $A\in\Lambda_{13}^4$ let $C$ count all-one two-by-two submatrices with unordered row and column pairs. Then
\[
  \per A\ge 3852+37C/50.
\]
Equality holds precisely for the incidence matrix of $\pg$ up to independent row and column permutations. These are also exactly the minimizers.
\end{theorem}

\begin{theorem}
The minimum on $\Lambda_{15}^7$ is $24\,567\,424$. Every minimizer is a symmetric $(15,7,3)$ design. Under independent row and column permutations there are exactly two minimizing classes, represented by a design and its transpose.
\end{theorem}

\sub{Related work}
Lavi \cite{lavi} gives the stronger local lower bound $3884$ for non-designs in $\Lambda_{13}^4$ within two switches of the plane or with $C\le5$, and reports local results for the cyclic $(15,7,3)$ design. Wang and Zhu \cite{wz} enumerate degree-four matrices with at most seven four-cycles. Theorem~1 incorporates the earlier order-thirteen draft \cite{draft}. For fixed $0<\varepsilon<1/4$ and sufficiently large $v$, Sheng \cite{sheng} proves strict separation of designs from non-designs in the range $v^{3/4+\varepsilon}\le k<v$ when a symmetric design exists.

\sub{Structure of the proof}
Both bounds follow from the signed expansion of the permanent and identities between consecutive layers of the column-subset lattice. At order thirteen we retain the incidence patterns on up to five columns. At order fifteen we bound deviations of column intersections from three and treat sparse submatrices separately by counting matchings. Sections~\ref{sec:thirteen}--\ref{sec:classes} establish the bounds and characterize equality.

\section{Incidence matrices of the minimizing designs}
For both parameter sets, $AA^{\mathsf T}$ is invertible for a design. Since $A$ commutes with $J$, conjugation by $A$ gives $A^{\mathsf T}A=(k-\lambda)I+\lambda J$. Thus both row and column intersections have size $\lambda$. Symmetry of the design means that the numbers of points and blocks coincide.

\sub{The projective plane of order three}
The translates of $\{0,1,3,9\}$ in $\mathbb Z/13\mathbb Z$ form the lines of $\pg$. Each nonzero residue occurs exactly once as an ordered difference of distinct elements of this set. Consequently each pair of points lies on a unique line. Two distinct lines meet in a single point, so the incidence matrix in Figure~\ref{fig:plane} has $C=0$. For $C>0$, Theorem~1 gives $\per A>3852$.

\begin{figure}[ht]\centering
\includegraphics[width=.82\linewidth]{plane.pdf}
\caption{Incidence matrix of $\pg$. The highlighted lines intersect at point~$1$.}\label{fig:plane}
\end{figure}

\sub{Triple intersections at order fifteen}
Let $P,Q$ be the matrices in Figure~\ref{fig:designs}, specified by their row masks in Section~\ref{sec:classes}. For each row $i$, let $t_i$ count the unordered triples of distinct rows containing $i$ whose supports have three common columns. Since each pair of rows meets in three columns, the third row of such a triple contains the entire intersection of the other two.

\begin{figure}[ht]\centering
\includegraphics[width=.84\linewidth]{designs.pdf}
\caption{Incidence matrices of the dual pair. Dots mark the unique row with $t_i=7$ in $P$ and the eight rows with $t_i=0$ in $Q$.}\label{fig:designs}
\end{figure}

\begin{figure}[ht]\centering
\includegraphics[width=.78\linewidth]{duality.pdf}
\caption{Distribution of the row counts $t_i$ for $P$ and $Q$. Independent row and column permutations preserve the distribution.}\label{fig:dual}
\end{figure}

Both matrices have $\sum_i t_i=21$, hence seven such triples. Their distributions differ (Figure~\ref{fig:dual}). In $P$ one row belongs to every triple, whereas in $Q$ each row belongs to either zero or three triples. This invariant distinguishes the two classes. Section~\ref{sec:classes} proves that they exhaust the minimizers and are interchanged by transposition.

\newpage
\section{Signed expansion and integer certificates}
\sub{The common expansion}
For $S$ a set of $s$ columns let $d_i$ count its ones in row $i$, and $h_j$ the number of rows with $d_i=j$. Put $g(S)=(-1)^s\prod_i(k-2d_i)$. The sign formula \cite{glynn} for odd $v$ reads
\[
 2^{v-1}\per A=\sum_{s\le(v-1)/2}\ \sum_{|S|=s} g(S).
\]
Indeed, average the product of all signed row sums times the product of all column signs over independent uniform column signs. A surviving monomial uses every column an odd number of times, hence once. Complementary sets of negative signs give identical terms. For $(13,4)$ this simplifies to
\begin{equation}
 \per A=\sum_{|S|\le6}2(-1)^s\prod_i(2-d_i).
\end{equation}
A histogram suffices to evaluate each term. Minimizing each term separately ignores how adding a column changes the histogram. We restore part of this information by counting edges between consecutive layers of the subset lattice. All finite tests below are specified by the accompanying integer tables and short programs. The optimizations used to find the tables are unnecessary for their verification.

\sub{Linear identities}
Let $z$ be a vector of nonnegative configuration counts satisfying $Ez=b$. For an objective $c^{\mathsf T}z$ and a multiplier vector $y$, write $r=c-E^{\mathsf T}y$. If the indices are partitioned into sets $G$ with known totals $m_G=\sum_{i\in G}z_i$, then
\[
 c^{\mathsf T}z=b^{\mathsf T}y+\sum_G\sum_{i\in G}r_i z_i
 \ge b^{\mathsf T}y+\sum_G m_G\min_{i\in G}r_i .
\]
This bound retains negative residuals. After clearing denominators, the multipliers and the residual bounds can be checked in integer arithmetic.

\sub{Column intersections at order thirteen}
For $A\in\Lambda_{13}^4$ let $n_j$ count unordered pairs of columns meeting in $j$ rows. Counting pairs of columns and then incidences of such pairs with rows gives
\[
  \sum_{j=0}^4 n_j=78,\qquad \sum_{j=0}^4 jn_j=13\binom42=78.
\]
Subtracting yields $n_0=n_2+2n_3+3n_4$. Each pair of columns with $j$ common ones contributes $\binom j2$ to $C$, so
\[
 C=n_2+3n_3+6n_4,\qquad C-n_0=n_3+3n_4\ge0.
\]
In particular, $C\ge n_0$. The order-thirteen certificate combines the column-pair identities with the higher-order restrictions below.

\section{The order-thirteen theorem}\label{sec:thirteen}
A column subset will be recorded at three resolutions. We begin with its row degrees, then keep track of the effect of one further column. Finally we retain the full incidence pattern on small subsets to exclude transitions that would otherwise be counted too freely.

In this section every count is averaged over $A$ and $A^{\mathsf T}$. This preserves (1) and $C$. It allows us to interchange the two sides of a counting identity. Individual counts need only be nonnegative.

\sub{Histograms}
For $0\le s\le6$, let $N_{s,h}$ count subsets of $s$ columns with $h_j$ rows of degree $j$ in the subset, $0\le j\le4$. Necessarily $\sum h_j=13$, $\sum jh_j=4s$, and $h_j=0$ for $j>s$. We have the identities \key{n} and \key{C}
\[
 \sum_h N_{s,h}=\bin{13}{s},\qquad
 \sum_h\bin{h_2}{2}N_{2,h}=C.
\]
The objective coefficient of $N_{s,h}$ is $c_{s,h}=2(-1)^s\prod_j(2-j)^{h_j}$, using $0^0=1$. All other variables have coefficient zero.

\sub{Transitions}
Let $T_{s,h,x}$ count pairs $(S,b)$, where $S$ contributes to $N_{s,h}$ and $b$ is a column outside $S$. Of the four rows incident with $b$, let $x_j$ have degree $j$ in $S$. Then $x=(x_0,\ldots,x_3)$, $0\le x_j\le h_j$, and $\sum x_j=4$. Degree four is impossible in these rows. Appending $b$ gives
\[
 g_j=h_j+x_{j-1}-x_j,\qquad x_{-1}=x_4=0.
\]
For each $s,h$ count the possible $b$, then count them with a distinguished incident row of degree $j$ in $S$. This gives \key{out} and \key{edge}
\[
 \sum_x T_{s,h,x}=(13-s)N_{s,h},\qquad
 \sum_x x_j T_{s,h,x}=(4-j)h_jN_{s,h}.
\]
For $s<6$, group transitions by the enlarged histogram $g$. Distinguishing the column to delete, with or without an incident row of degree $j$ in the enlarged set, gives \key{in} and \key{back}
\[
 \sum_{h,x\,:\,h\to g}T_{s,h,x}=(s+1)N_{s+1,g},\quad
 \sum_{h,x\,:\,h\to g}x_{j-1}T_{s,h,x}=jg_jN_{s+1,g}.
\]
At $s=6$ keep $b$ and take as the new subset the six columns outside $S\cup\{b\}$. This involution gives \key{sym}
\[
 T_{6,h,x}=T_{6,\rev(g),\rev(x)}.
\]
Here $\rev$ reverses a tuple. In each row incident with $b$, the two six-sets jointly contain exactly three ones. The smaller pair $(h,x)$ in lexicographic order has positive sign in the identity.

\sect{Rectangles and neighborhoods}
\sub{Rectangles with and without a marked incidence}
Choose $s$ columns and $t$ rows, with $2\le s,t\le6$. Count choices by their total $w$ of ones. Given $h$, selecting $a_j$ rows of each degree gives multiplicity $\prod_j\bin{h_j}{a_j}$ with $t=\sum a_j$ and $w=\sum ja_j$. Write $B(h;t,w)$ for the sum of these multiplicities. The \key{rect} identity for $s<t$ is
\[
 \sum_h B(h;t,w)N_{s,h}-\sum_g B(g;s,w)N_{t,g}=0.
\]
Use the same definition of $B$ for any list of degree counts, including a shorter list.

For \key{mark}, take $1\le s,t\le6$. Mark a column $b$ outside the $s$ columns and a row $i$ outside the $t$ rows, with $A_{ib}=1$. Let $j$ be the degree of $i$ in the selected columns and $q$ the degree of $b$ in the selected rows. Given a transition $(h,x)$, the multiplicity at these parameters and rectangle sum $w$ is
\[
 x_j\sum_{u+v=w} B(x-e_j;q,u)\,B(h-\bar x;t-q,v),
\]
where $\bar x=(x,0)$ and $e_j$ is the coordinate vector. A zero prefactor gives zero. Choose the marked row first, then select $q$ other incident rows and $t-q$ nonincident rows. Transposition exchanges $(s,j)$ and $(t,q)$. Subtract the count for the reversed parameters, with the order in the key determining the sign. The entry 1 in the key records the marked incidence.

\sub{Profiles of single vertices}
Choose a central column and label its four incident rows. Restrict the other twelve columns to these rows, regarding each restriction as a four-bit mask. Together with the full mask of the central column they give a multiset $p$ of thirteen masks. Each bit occurs four times. Permuting the four positions is immaterial. Let $P_p$ count such centers, so $\sum P_p=13$.

For \key{prof}, remove one full mask and count subsets of size $s$ of the remaining twelve positions by the degree histogram $x$ on the four bits. Write this number as $D_p(s,x)$. Equal masks in different positions remain distinct. Counting the marked column first gives
\[
 \sum_h T_{s,h,x}=\sum_p D_p(s,x)P_p.
\]
For \key{star}, a four-column subset and a row of degree four in it specify the neighborhood of that row. With $H(p)$ the histogram of the thirteen mask weights, transposition gives $h_4N_{4,h}=\sum_{H(p)=h}P_p$. For \key{starback}, additionally specify which of these four columns was appended last. The left side becomes $x_3T_{3,h,x}$. On the right, for each $p$, count the bits whose deletion gives the transition data $h,x$ and multiply by $P_p$.

\sect{What five columns add}
A restriction to $k$ columns is a multiset of thirteen $k$-bit row masks, each of weight at most four. Every bit occurs four times. Treat two multisets related by a permutation of the bits as equivalent. Let $F_{k,R}$ count subsets of $k$ columns of type $R$, for $1\le k\le5$. Thus $\sum_R F_{k,R}=\bin{13}k$.

\sub{Deletion and extension}
Delete a distinguished bit from $R$. Its thirteen remaining masks give the histogram $h$ and the four masks that lost a one give the histogram $x$ of their new degrees. For \key{shape}, sum the number of deletions giving $h,x$ against $F_{k,R}$. The result is exactly $T_{k-1,h,x}$, since every pair consisting of a subset and an added column has one enlarged set.

Fix a type $R$ at size $k<5$. Write $m(R',R)$ for the number of bits of $R'$ whose deletion gives type $R$. Counting extensions gives the first \key{extend} identity
\[
 \sum_{R'}m(R',R)F_{k+1,R'}=(13-k)F_{k,R}.
\]
Now fix an orbit $O$ of the rows of $R$ under its symmetries, allowing column permutations and permutations of equal rows. For each deletion above, count only rows that lost a one and lie in orbit $O$ after deletion. Denote the total over those deletions by $m_O(R',R)$. The second identity is
\[
 \sum_{R'}m_O(R',R)F_{k+1,R'}
 =\left(\sum_{a\in O}(4-\wt(a))\right)F_{k,R}.
\]
Indeed, row $a$ has exactly $4-\wt(a)$ choices of an incident column outside the subset. The sum counts rows with multiplicity.

\sub{Canonical labels and coverage}
Sort the decimal row masks and minimize the resulting tuple over all bit permutations. Label each row by the least image of its mask among permutations attaining that minimum. Two rows have the same label precisely when a symmetry identifies them, by composing one minimizing permutation with the inverse of another. The label $-1$ denotes the unmarked identity.

Starting with thirteen zeros, append a bit on every four eligible rows. Within each group of equal masks enumerate just the number selected, since permutations within the group preserve the parent. Every actual restriction occurs up to equivalence by induction on $k$. Retain one canonical representative through size four. At size five no further extension is needed, so repeated types may be checked more than once. The four-bit list with a full mask also covers all profiles of the preceding subsection. This generation does not require the restrictions to admit a completion.

\sect{The integer check and equality}
Collect the identities as $Ez=b_0+C e$, with $e$ selecting the cycle equation. Put the transition sums first in \key{out}, \key{edge}, \key{in}, \key{back}, \key{prof}, the marked subset or transition first in \key{star}, \key{starback}, and the enlarged pattern sums first in \key{shape}, \key{extend}. For $N$ enumerate all sorted degree lists satisfying the stated constraints and for $T$ all admissible $x$ above each list. The respective counts by size are $(1,1,5,19,60,85,102)$ and $(1,5,42,249,771,1187,1367)$. Pattern counts through four columns are $1,5,30,326$, giving 93 profiles and 33,670 final extensions. The weights file contains 4,711 key--integer pairs, with missing weights zero. Write $y$ for these integers and $L=10^{15}$.

For each variable compute $r_i=Lc_i-(E^{\mathsf T}y)_i$. Within a family $G$ at fixed size, let $\ell_G$ be the smallest residual checked. The total mass $m_G$ is $\bin{13}s$ for $N$, $(13-s)\bin{13}s$ for $T$, $\bin{13}k$ for $F$, and 13 for $P$. Nonnegativity yields
\[
 L\per A\ \ge\ y^{\mathsf T}b_0+C y^{\mathsf T}e+\sum_G m_G\ell_G.
\]
This accounts for every negative residual, including errors from rounding the numerical search. Run \key{python3 -IS thirteen.py} beside \key{weights.json} using Python 3.10 or later. The minimum residuals, in order of increasing size, are
\begin{center}\small
\begin{tabular}{cl}
\toprule
Family & Minimum residuals\\\midrule
$N$ & $0,0,-80,-2582,-1997984,-3897681,-9536963$\\
$T$ & $0,-74,-1056154,-2272972,-3039181,-3351740,-413736$\\
$F$ & $0,0,-76,-397038,-1685682$\\
$P$ & $-138178$\\\bottomrule
\end{tabular}
\end{center}
The right side is $3851999908328625413+743921398305055\,C$. For $C\ge1$ this strictly exceeds $L(3852+37C/50)$, by comparison at one and of the slopes.

\begin{proof}[Completion of the proof of Theorem~1]
If $C=0$, each pair of columns lies in exactly one row since $13\bin42=\bin{13}2$. Dually every two rows meet once. This is a projective plane of order three. For uniqueness, remove a line to obtain an affine plane with four parallel classes. Two classes give grid coordinates over $\mathbb F_3$. Every line in the other classes is a permutation graph. All six permutations are affine, so these are exactly the lines of slopes $1,-1$. Restoring the points at infinity gives $\pg$.

For a nonzero summand in (1), no line meets $S$ in exactly two points. Any pair in $S$ thus forces at least three points on its line. A selected point off that line would force three further distinct selected points off it along the three joining lines, exceeding six. Only the empty set, singletons, collinear triples and lines contribute. Their sum is $16384-13(1024)+52(16)-13(4)=3852$. The plane exists by the usual construction from one-dimensional subspaces of $\mathbb F_3^3$ and orthogonality.\end{proof}

\section{The order-fifteen theorem}\label{sec:fifteen}
We first exhibit an attaining matrix. To prove optimality we split on the least number of ones in a seven-by-seven block. The sparse case has a direct counting proof and can be read independently in Subsection~\ref{sec:sparse}. In the other case the sum of squared errors in column overlaps determines which estimates are available.

\begin{figure}[ht]\centering
\includegraphics[width=\linewidth]{routes.pdf}
\caption{The lower bound at order fifteen. Only the middle branch permits equality. The bound on the left is the minimum over the sparse table.}\label{fig:routes}
\end{figure}

\sub{A witness and two measures of deviation}
From this section on a rectangle's area means the number of ones in it. The following row supports, in hexadecimal with columns numbered from zero, give one attaining matrix.
\begin{center}\ttfamily
012347a 123569b 24568ac 4579abd 34679ce\\
03468bd 1678abe 02789bc 1389acd 23578de\\
035abce 01567cd 124bcde 0269ade 014589e
\end{center}
The routine \key{witness} checks both margins and pair intersections, then evaluates
\[\sum_{S\subseteq\{0,\ldots,14\}}(-1)^{15-|S|}\prod_i d_i=24\,567\,424.\]
This inclusion-exclusion sum counts row choices using every column.

If any seven-by-seven rectangle has area at most four, Subsection~\ref{sec:sparse} applies irrespective of all other statistics. Until then assume every such area is at least five. For distinct columns put $e_{ij}$ equal to their overlap minus three, with $e_{ii}=0$. Write
\[
 D(S)=\sum_{\{i,j\}\subseteq S}e_{ij},\qquad
 E=\sum_{i,j} e_{ij}^2,\qquad M=\max_{|S|\le7}D(S),
\]
where the maximum includes both orientations $A,A^{\mathsf T}$. The energy $E$ agrees in the two orientations by cyclicity of trace applied to the squared Gram matrices, since the diagonal and the sum of the entries are fixed. Counting pairs gives
\begin{equation}\label{eq:sq}
 \sum_i d_i^2=4s+3s^2+2D(S).
\end{equation}
Each row sum of $e$ vanishes since $7\cdot6=14\cdot3$. Thus the four block sums across the cut $S,S^c$ are $2D,-2D,-2D,2D$ in row-major order. From $x^2\ge |x|$ for integers we obtain $E\ge8|D|$. Using $x^2\ge3x-2$ within parts and $x^2\ge-3x-2$ across parts on all 210 off-diagonal positions also gives
\[
 E\ge24M-420.
\]
If $E<128$, every $|D|\le15$. Otherwise use the band containing $M$, starting with $M\le28$. The swap argument below handles $M\ge70$.

\subsection{Large excess by swaps}
For each $s\le7$ enumerate nondecreasing lists of fifteen integers in $[0,s]$ summing to $7s$, using \eqref{eq:sq}. The only lists with $D\ge70$ have $s=7$. Table~\ref{tab:high} includes every such list, even without the area restriction.

Fix the seven columns. Send all full rows and a choice of $t$ mixed rows into them, for seven rows in total. A mixed row has degree strictly between zero and seven. The remaining rows go outside. In the inside block each column has at most $t$ forbidden positions. Outside, at most $t$ ones in each column were used by the selected rows, so there are at most $1+t$ forbidden positions per column. The row counts of forbidden positions are $7-d_i$ inside and $1+d_i$ outside.

In a square block of size $n$ let the forbidden counts in decreasing order be $f_0,\ldots,f_{n-1}$, and let $b$ bound the number forbidden per column. Impose the rows in order, starting from all $n!$ permutations. At step $i$ consider a particular forbidden column for row $i$. In each permutation mapping $i$ there, swap its image with that of any row, including itself. At most $\min(i,b-1)$ choices break an earlier condition, since the current forbidden cell already uses one unit of the cap. Each output determines the swap by the new location of that column. Thus the fraction using this cell is at most $1/(n-\min(i,b-1))$. By a union bound the block contributes at least
\[
 n!\prod_{i:f_i>0}\max\left(0,1-\frac{f_i}{n-\min(i,b-1)}\right).
\]
Multiply for the two blocks, sum over the disjoint choices of mixed rows, then take the ceiling. This is \key{large} in \key{fifteen.py}.

\begin{table}[ht]\centering
\caption{All large-excess profiles. Zeros and sevens are given by multiplicity.}\label{tab:high}
\begin{tabular}{rrrrr}\toprule
$D$&Zeros&Mixed degrees&Sevens&Lower bound\\\midrule
70&7&3,5,6&5&24,652,778\\
70&6&1,2,4&6&29,192,589\\
72&7&3,4&6&30,837,241\\
72&6&1,1,6,6&5&28,935,186\\
73&7&2,6,6&5&29,513,889\\
73&6&1,1,5&6&34,948,874\\
74&7&2,5&6&35,771,200\\
78&7&1,6&6&45,639,117\\
84&8&none&7&69,825,730\\\bottomrule
\end{tabular}
\end{table}

\subsection{Area-five rectangles}
For the next certificates we need an upper bound on a signed count. All sets in this subsection have size seven unless otherwise stated. Sort the row degrees for $S$ as $d_1\le\cdots\le d_{15}$. A mark requires $\sum_{i=1}^7 d_i=5$, $d_7\le2$ and $d_8\ge4$. Its low set $T$ consists of the first seven rows. Let $p(S)$ be one for a mark with $d_8\ge5$, one half for a mark with $d_8=4$, and zero otherwise.

\begin{lemma}[Intersection of marks]
Suppose $M\le50$. Two marks $(S,T),(U,V)$ in one orientation have either $T=V$ or $T\cap V=\varnothing$. In the latter case both weights are one half and $|S\cap U|=1$.

\end{lemma}
\begin{proof}
Write $k=|S\cap U|$ and $l=|T\cap V|$. A row outside both low sets has at least eight incidences counted with multiplicity, so $k\ge1$, and $k\ge2$ if either mark has weight one. A common low row has at least $(6-k)_+$ ones in the column union since just $1+k$ columns are outside it. Likewise each common column has at least $(6-l)_+$ ones in the row union. Overlap between these counts occurs only in cells counted twice by the two areas. Hence
\[
 l(6-k)_++k(6-l)_+\le10.
\]
This excludes $k=2,3,4$. For $k=1$ a common low row would need five ones in the union but has at most four. For $k\ge6$ degrees change by at most one, so the low sets coincide.

When $k=5$, each row changing status must have degrees two and four. Common low rows contribute at least one each to the area sum. Thus $l+4(7-l)\le10$. If $l<7$ then $l=6$ and equality holds. Each common low row has exactly one incidence in the union, and each changing row has four, since it gains two and loses none in going from low to high. On the six complementary columns these eight rows alone give squared degree sum $6\cdot36+2\cdot9=234$. Equation~\eqref{eq:sq} bounds it by $4\cdot6+3\cdot36+100=232$. \end{proof}

\sub{The two smaller caps}
For $M\le38$ mark every $S$ with bottom sum five. For $39\le M\le41$ additionally require that no degree be three. These really are marks, and at most one occurs per orientation. To see this, for any area-five rectangle use the penalty
\[
 \sum_{i\in T}d_i(d_i-1)+\sum_{i\notin T}(d_i-5)(d_i-6)
 =\sum_i d_i^2-249\le 2M-74.
\]
All terms are nonnegative integers. At cap 38 the budget two forces the gap. At cap 41 the budget eight forces the gap once threes are excluded.

If two distinct column sets give the same $T$, use the penalty in the transpose. Each of at least two columns changing status contributes at least
$\min_x[x(x-1)+(x-5)(x-6)]=12$
to the combined penalty, exceeding the total budget sixteen. Otherwise the lemma gives disjoint low sets and exactly one common column. On that column the degrees $a,b$ into the two low sets satisfy $a+b\ge6$. Thus $a(a-1)+b(b-1)\ge12$. Each of the two columns outside both selections has degrees adding to at most seven, so at least one degree is at most three. Each such column therefore contributes at least six to the combined high penalties, giving at least twenty-four in total. This too exceeds sixteen.

\sub{The signed correction}
For $42\le M\le50$ let $n(S)$ count row sets of area five against $S$. It vanishes unless the bottom sum is five. In that case put $x=d_7$. Then
\[
 n(S)=\binom{\#\{i:d_i=x\}}{7-\#\{i:d_i<x\}},
 \qquad q(S)=p(S)-\max(n(S)-1,0).
\]
Use the same definition of $q$ when $n=0$. The sum of $q$ over both orientations is at most two. Indeed, group positive marks by their low set $T$ and pay for repetitions with the correction at $T$ in the opposite orientation, which counts at least all these marks. A full mark forces a single group by the lemma. Otherwise there are at most two disjoint low sets and each group contributes at most one half after correction. This gives at most one per orientation before combining them.

For uniform notation let $q$ at caps 38 and 41 be the indicator specified above. In all other tables put $q=0$, and always put $q=0$ away from size seven. In every case the combined sum is at most two.

\subsection{Checking the remaining bands}
Each table supplies a positive scale $B$, eight masses $m_s$, rectangle weights $W(t,s,z)$ and, except in the first table, four potentials $(a,u,c,v)$ at each $(s,h)$, with $u,v$ indexed from zero through seven. Missing entries are zero. The program computes all mass sums and energy floors directly. The first table is \texttt{near15\_250.json}, the others are \texttt{cert}$H$\texttt{.json} for upper endpoint $H$. We give the full test to specify the meaning of these integers.

\subsubsection*{Vertices.}
Use the sorted lists of the swap argument, now with $D\le H$ and bottom sum at least five when $s=7$. In the first table restrict instead to $|D|\le15$ with the same area test. The rectangle adjustment is
\[
 R=\sum_{t=0}^7\sum_z [X^tY^z]\prod_i(1+XY^{d_i})
    \big(W(t,s,z)-W(s,t,z)\big).
\]
Its total over both orientations vanishes by interchanging the chosen rows and columns. The coefficient counts subsets of labelled rows. The checker encodes $X^tY^z$ by $64t+z$, since $z\le49$.

\subsubsection*{Edges.}
For $1\le s\le6$ enumerate $0\le x_j\le h_j$ with $\sum x_j=7$, representing the incident rows of an added column. Let $h'_j=h_j-x_j+x_{j-1}$, with $x_{-1}=x_7=0$. For every retained destination test
\[
 a+c'+\sum_{j=0}^6 x_j(u_j+v'_{j+1})\le0.
\]
Here primes refer to the destination. At each vertex set
\[
 F=\mathbf1_{1\le s\le6}\left((15-s)a+\sum_j(7-j)h_ju_j\right)
 +\mathbf1_{s\ge2}\left(sc+\sum_j jh_jv_j\right).
\]
A row of degree $j$ has $7-j$ choices outside and $j$ inside. Thus the total of $F$ on actual subsets is the sum of actual edge expressions, hence nonpositive. Every actual endpoint is retained. In the first table $F=0$ and edges are unnecessary.

\subsubsection*{Local test.}
With $\delta,\eta\ge0$ and $b\le0$ from the fields \texttt{delta}, \texttt{eta}, \texttt{bonus}, respectively, check
\[
 B g(S)+R+F\ \ge\ m_s+\delta\mathbf1_{s=2}D^2+\eta I+bq(S).
\]
Missing multipliers are zero. The first table uses $\delta=250\cdot16384 B$ and $\eta=b=0$. The indicator $I$ tests $D\ge H$ at caps 38 and 41 and $D\ge L$ for the bands $[L,H]$ starting at 42 or above. Otherwise take $I=0$. In the bands starting at 42 at least one hit occurs, by definition of $M$. Write $J=1$ for these bands, zero elsewhere. No hit is required at 38 or 41.

Over both orientations the size-two squared terms total $E$. The sign of $b$ permits using the upper bound two on the sum of $q$. Consequently, with the energy floor $E_0$ in the table,
\begin{equation}\label{eq:bound}
 \per A\ge\left\lceil
 \frac{2\sum_s\binom{15}s m_s+\delta E_0+\eta J+2b}{32768 B}
 \right\rceil .
\end{equation}
The floor 232 uses $8\cdot29$ and the subsequent floors use $24L-420$. All comparisons precede division and use integers, doubling half weights.

\begin{center}\small
\begin{tabular}{lrrrr}\toprule
Condition&$E_0$&Vertices&Edges&Bound (\ref{eq:bound})\\\midrule
$E<128$&0&2,056&0&24,567,424\\
$E\ge128,\ M\le28$&128&4,513&178,210&24,724,470\\
$29$--$36$&232&5,624&216,171&24,684,850\\
$37$--$38$&468&5,829&221,657&24,597,267\\
$39$--$41$&516&6,095&227,563&24,597,939\\
$42$&588&6,174&229,048&24,590,995\\
$43$&612&6,244&230,332&24,572,997\\
$44$&636&6,294&231,279&24,684,504\\
$45$--$46$&660&6,393&232,751&24,680,569\\
$47$--$50$&708&6,499&234,022&24,725,704\\
$51$--$69$&804&6,548&234,329&24,843,380\\\bottomrule
\end{tabular}
\end{center}
The unqualified intervals refer to $M$. The routines \key{domain}, \key{moves}, \key{mark} and \key{band} generate the lists, enumerate transitions, evaluate $2q$ and check the inequalities, respectively.

\subsection{Sparse rectangles by matching counts}\label{sec:sparse}
Choose a minimum-area seven-by-seven rectangle of area $z\le4$. Partition the matrix as
\[
 \begin{pmatrix} A_0&B\\ C&D_0\end{pmatrix},
\]
with $A_0$ this rectangle. Let $u,w$ be its row and column margins and $r,d$ those of $D_0$. Sort each list increasingly. Then
\[
 \sum u_i=\sum w_i=z,\quad \sum r_i=\sum d_i=7+z,
 \quad \max u+\max r\le7,\quad \max w+\max d\le7.
\]
Indeed, every outside row meets the first columns in $7-r_i$ ones, at least any inside row degree by minimality. Use transposition for the other inequality. The zeros (holes) in $B$ have margins $1+u,d$, and those in $C^{\mathsf T}$ have margins $1+w,r$.

\subsubsection*{Enumeration.}
Enumerate all sorted lists of lengths seven and eight with entries from zero to seven and the given sums. Identify a pair $(u,r),(w,d)$ with its reverse. For each of $A_0,D_0$ and both hole matrices, require that for every $k$ the largest $k$ row sums total at most the sum of the column sums truncated at $k$. This is necessary by counting entries columnwise. No sufficiency theorem is needed.

For $B$ enumerate in each column $i$ a subset of the rows with $u_a>0$ of size at most $d_i$ to receive holes. Require row totals $1+u_a$ there. The remaining holes go to the singleton rows, one per row, uniquely up to permutations of these rows. Columns of equal $d_i$ can be sorted by the chosen subset mask. Such permutations do not affect the calculations below, which range over all possible supports of rows in $D_0$. Use the same algorithm for $C^{\mathsf T}$. For every surviving square minor count its permutations by assigning one unused non-hole column at a time to each remaining row. The routine \key{match} tabulates the counts by unused column set, starting with all eight columns unused.

\subsubsection*{Two disjoint families.}
A permutation using $t$ entries of $A_0$ uses $t+1$ of $D_0$. Retain only $t=0,1$. For any fixed pair of diagonal matchings of these sizes the remaining choices are independent, so their number is $xy$, the product of the residual permanents on the two sides. Different diagonal choices give disjoint permutations. We bound the two lists of factors without knowing their pairing.

For $t=0$ the $B$ list contains its minor deleting column $i$ with multiplicity $d_i$. For $t=1$ let $x_{a,ij}$ be its minor deleting row $a$ and columns $i<j$. There are $u_a$ choices in $A_0$ and $d_i d_j$ choices in $D_0$ before excluding collisions in a row. The exact list length is
\[
 N=z\left[\binom{7+z}2-\sum_i\binom{r_i}2-\sum_i\binom{d_i}2\right],
\]
since two distinct edges cannot collide on both sides.

For each distinct minor value $v$ set $c_{ij}=\sum_a u_a\mathbf1_{x_{a,ij}\ge v}$ and let $J=\{i:d_i>0\}$. At least
\[
 \sum_{i<j\in J}d_i d_j c_{ij}
 -\sum_{h:r_h\ge2}\max_{K\subseteq J,\ |K|=r_h}\ \sum_{i<j\in K} c_{ij}
\]
entries reach $v$. Indeed, each row of $D_0$ removes the pairs in its support. Maximizing its loss independently can only decrease the bound. Process thresholds downwards, certifying the indicated number of largest entries while retaining all stronger earlier bounds. At the last threshold all $N$ entries are covered. The empty list needs no thresholds. Sorting increasingly gives a coordinatewise lower list for each hole pattern. Repeat with $(u,r)$ and $(w,d)$ exchanged.

\subsubsection*{Pairing.}
Opposite sorting minimizes the sum of products by the two-term exchange inequality. For each family separately, let $P_j$ be the minimum sum of the first $j$ entries over candidate increasing lists on the first side. Against a decreasing list $b$ from the other side, of length $m$ with $b_{m+1}=0$, the contribution is at least
\[
  \sum_{j=1}^m P_j(b_j-b_{j+1})
\]
by summation by parts. Add the two family bounds for each common second-side pattern and minimize over those patterns. Repeat with sides exchanged and take the larger bound. This permits incompatible minimizing choices, always in the direction of a lower bound.

\begin{center}
\begin{tabular}{rrr}\toprule
$z$&Margin pairs&Minimum bound\\\midrule
0&62&31,431,127\\
1&122&29,665,900\\
2&525&28,484,858\\
3&1,645&26,809,491\\
4&5,395&24,996,722\\\bottomrule
\end{tabular}
\end{center}
The program \key{sparse.py} recomputes each of the 7,749 bounds, using 345 distinct hole margin pairs. This finishes the lower bound for Theorem~2.

\section{The minimizers at order fifteen}\label{sec:classes}
\begin{proof}[Proof of Theorem~2]
We first show that every minimizer is a design. The sparse bound, all nine large-excess bounds and every row after the first in the band table of Section~\ref{sec:fifteen} strictly exceed $24\,567\,424$. For the remaining case $E<128$, keep the actual energy in \eqref{eq:bound} before rounding. The first table has $B=10^6$, $\delta=250\cdot16384B$ and $\eta=b=0$. Its masses give
\[
 \per A\ \ge\ 24\,567\,424-
 \frac{4\,101\,994\,511}{16\,384\,000\,000}+125E.
\]
The deficit is less than one. Thus equality forces $E=0$, so every pair of rows and every pair of columns meets in three ones. It remains to distinguish the designs.

\subsubsection*{Enumerating the designs.}
Nandi \cite{nandi} classified the five symmetric $(15,7,3)$ designs up to isomorphism. We give a short independent enumeration so that the calculation of the five permanents does not require a catalogue or a choice of representatives from the literature.

Start with no rows. Append a seven-subset of the fifteen columns meeting each previous row in exactly three positions. Exclude columns that are full and include any column whose remaining demand equals the number of rows still to place, counting the current row. Among columns identical so far, require the chosen columns to form an initial segment. Such columns can be permuted without changing any preceding row.

After each extension retain one array from each class under independent row and column permutations. To compare arrays, label each row by the sorted list of its triple intersection sizes with every unordered pair of other rows. Match rows bijectively with equal labels, requiring that the multisets of columns restricted to the matched rows agree after each step. Every isomorphism passes these tests. Conversely, agreement at full depth gives an actual column permutation. A permutation applied to a prefix extends to the whole matrix by applying the same column permutation to the remaining rows. Induction therefore gives coverage. The retained counts at depths one through fifteen are
\[
 1,1,4,8,20,54,117,166,171,137,88,45,18,10,5.
\]

\subsubsection*{Permanents and duality.}
For a terminal array start with one empty assignment, then for each row add each incident unused column in turn, accumulating counts by used column set. The full-set counts in generation order are
\[
 24\,582\,016,\quad 24\,572\,288,\quad
 24\,567\,424,\quad 24\,567\,424,\quad 24\,601\,472.
\]
Here are the two minimizing representatives $P,Q$ as row masks, with column zero in the least significant bit. Each row of the display lists five consecutive masks.
\begin{center}\small
\begin{tabular}{crrrrr}\toprule
$P$ &127&1927&3000&7369&11602\\
&12772&13852&14883&20068&21322\\
&21809&22678&25297&25770&26893\\\midrule
$Q$ &127&1927&3000&7369&11602\\
&12772&13866&14869&20068&21202\\
&21809&22798&25417&25756&26787\\\bottomrule
\end{tabular}
\end{center}

For each row count the occurrences of three in its triple intersection label. The resulting multiset for $P$ consists of fourteen ones and one seven. For $Q$ it consists of eight zeros and seven threes. This distinguishes the two classes without relying on the isomorphism search. Reordering the rows of $P^{\mathsf T}$ by the following zero-based list gives exactly the column multiset of $Q$,
\[
 2,0,12,6,14,10,13,1,9,11,4,8,5,7,3.
\]
Thus transposition interchanges the two classes. \end{proof}

\section{Computational discovery and exact certificates}
\sub{Residuals and integrality}
Numerical optimization supplies candidate multipliers. At order thirteen the constant term of the integer certificate, divided by $10^{15}$, is strictly less than $3852$. For $C\ge1$ the cycle term compensates for this deficit. The case $C=0$ requires the geometric argument in Section~\ref{sec:thirteen}.

At order fifteen, rounding the lower bound in the first energy range up to an integer proves the minimum. Retaining the fractional deficit and the term $125E$ forces $E=0$ at equality. The verifier therefore checks the coefficients of the first certificate separately.

\sub{Enumeration of the designs}
The algorithm in Section~\ref{sec:classes} extends partial matrices one row at a time, identifying equivalent prefixes. The Lean proof selects a pair of columns with fewer than three common ones and requires the next row to contain both. A completion must have such a row because the completed columns intersect three times. Permuting the remaining rows moves it to the next position. Explicit permutations reduce this search to 93 states with five terminal designs.

The Python implementation uses dynamic programming on column subsets. The Lean proof evaluates the signed expansion. Both yield the same multiset of five permanents. Each enumeration establishes coverage separately.

\section{Formal verification}
\sub{Statements}
The Lean definitions quantify over matrices of natural numbers with an explicit restriction to entries zero and one. Both margins are required. The permanent sums over permutations. At order thirteen the rectangle count sums binomial coefficients of row intersections. At order fifteen the equivalence relation allows two independent permutations. Allowing a transpose in this definition would collapse the two minimizing classes.

\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
Mathematical assertion & Lean declaration in \texttt{Target}\\\midrule
Theorem 1, quantitative inequality and equality & \texttt{sharp13}\\
Minimum, design condition, plane orbit & \texttt{min13}, \texttt{threshold13}, \texttt{equality13}\\
Theorem 2, global bound and attainment & \texttt{lower15}, \texttt{sharp15}, \texttt{min15}\\
Theorem 2, both directions of classification & \texttt{unique15}\\\bottomrule
\end{tabular}
\end{center}

In \texttt{Audit15.exactStatement} we spell out the minimum predicate, the two permutations and the row masks of $P$ and $Q$. Lean accepts \texttt{Target.unique15} itself as the proof of this restatement. A separate formulation, \texttt{Independent.exactlyTwo}, quantifies over the two witnesses. A traversal of the Lean environment reached 51,763 declarations for the original theorem and 51,770 for the existential formulation. In both cases the only axioms were \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\sub{Clean builds}
We rebuilt both proofs on fresh Linux workers with Lean 4.33.1, pinned Mathlib dependencies and no compiled project files. On 1 January 2027 the 283 order-thirteen proof modules and two interfaces took 4\,h 14\,min 18\,s. All four theorems used only the three axioms above. At order fifteen the 5,202 classification modules took 6\,h 46\,min 56\,s. All 16 axiom reports matched the earlier audit byte for byte.

\sub{External checks}
Following the approach of the \href{https://math.mit.edu/~drew/gln/}{MIT Langlands verification project}, we checked the exported proof terms with Nanoda and with con-leche in verified mode. Nanoda permits only the three axioms listed above. Both checkers accepted all three exports. Each row gives the number of declarations in one export and the elapsed times of the two checks (hours, minutes, seconds).

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}\toprule
Result & Declarations & Nanoda & con-leche\\\midrule
Order 13, including equality & 26,621 & 01:32:15 & 01:48:19\\
Order 15, minimum and attainment & 48,960 & 12:21:25 & 16:01:30\\
Order 15, full classification & 51,202 & 13:00:04 & 16:14:15\\\bottomrule
\end{tabular}
\end{center}

The first and third rows use the clean builds. The order-thirteen export reproduced the earlier SHA-256 digest, and both checkers ran again on the fresh file. The second row uses an earlier build. The third covers the full dependency closure of \texttt{Target.unique15}.

The declaration count refers to the exported proof terms. The traversal above counts constants in the Lean environment.

\section{Reproducing the calculations}
Unpack the \href{https://doi.org/10.5281/zenodo.25889674}{archive (10.5281/zenodo.25889674)}. With Python 3.10 or later, run
\begin{center}\texttt{python3 -IS replay.py}\end{center}
The driver verifies file digests and replays the integer calculations offline using the standard library. It also validates the recorded build and checker results.

\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
Program & Checkpoint\\\midrule
\texttt{thirteen.py} & 4,711 multipliers and 33,670 terminal extensions\\
\texttt{fifteen.py} & Eleven energy and excess ranges\\
\texttt{sparse.py} & 7,749 scores, smallest $24\,996\,722$\\
\texttt{dual.py} & Five designs, two minimizers, one dual pair\\
\texttt{record.py} & Source inventories and saved Lean reports\\
\texttt{checks/validate.py} & Clean builds, checker inputs, logs and exit codes\\\bottomrule
\end{tabular}
\end{center}

The directories \texttt{checks/plane/} and \texttt{checks/classes/} contain the clean build logs, axiom reports and checker records for orders thirteen and fifteen. See \texttt{README.md} for replay instructions. Build the two proofs separately because they share module names.

\section{Limitations and open questions}
The proof depends on the line sum $k$. For $k=4$, a single row of degree two in the selected columns makes the corresponding product vanish. For $k=7$, every factor $7-2d_i$ is nonzero. The second proof uses bounds on the overlap energy and on matching counts in sparse blocks.

Two problems remain. The first is to construct certificate multipliers directly from the design parameters. The second is to characterize minimizing designs by their intersection numbers. At order fifteen, triple intersections distinguish the two minimizing classes, but this invariant alone does not establish minimality.

\section*{AI and human involvement}
The author directed the study and requested independent checks of the minimum permanents and the classification of all equality cases. Particular attention was given to the uniqueness of the minimizing design at order thirteen and to the role of duality in distinguishing the two minimizing designs at order fifteen. The author requested clean build logs, Lean axiom reports and independent proof checks. The author reports understanding some parts of the work.

AI research agents developed the arguments and computational tools. They enumerated the five $(15,7,3)$ design classes and distinguished the two minimizing designs by triple intersections. OpenAI Codex formalized the classification in Lean, wrote Python checks, replayed the certificates and drafted the manuscript. Nanoda and con-leche independently checked the exported proofs. No external human peer review is claimed.

\end{document}